\documentclass[11pt]{article}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{microtype}

\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{aliascnt}

\usepackage{xcolor}
\usepackage{enumitem}

\usepackage[round,authoryear]{natbib}
\usepackage{xurl}
\usepackage[
  colorlinks=true,
  linkcolor=blue!55!black,
  citecolor=blue!55!black,
  urlcolor=blue!55!black
]{hyperref}
\usepackage[nameinlink,noabbrev]{cleveref}

\hypersetup{
  pdftitle={The sharp cutoff for the Erdos sum of a primitive set},
  pdfauthor={Mark Kim}
}

\crefname{theorem}{theorem}{theorems}
\Crefname{theorem}{Theorem}{Theorems}
\crefname{lemma}{lemma}{lemmas}
\Crefname{lemma}{Lemma}{Lemmas}
\crefname{proposition}{proposition}{propositions}
\Crefname{proposition}{Proposition}{Propositions}
\crefname{corollary}{corollary}{corollaries}
\Crefname{corollary}{Corollary}{Corollaries}
\crefname{definition}{definition}{definitions}
\Crefname{definition}{Definition}{Definitions}
\crefname{remark}{remark}{remarks}
\Crefname{remark}{Remark}{Remarks}
\crefname{example}{example}{examples}
\Crefname{example}{Example}{Examples}
\crefname{section}{section}{sections}
\Crefname{section}{Section}{Sections}
\crefname{subsection}{section}{sections}
\Crefname{subsection}{Section}{Sections}
\crefname{figure}{figure}{figures}
\Crefname{figure}{Figure}{Figures}
\crefname{table}{table}{tables}
\Crefname{table}{Table}{Tables}
\crefname{appendix}{appendix}{appendices}
\Crefname{appendix}{Appendix}{Appendices}

\newtheorem{theorem}{Theorem}[section]

\newaliascnt{proposition}{theorem}
\newtheorem{proposition}[proposition]{Proposition}
\aliascntresetthe{proposition}

\newaliascnt{lemma}{theorem}
\newtheorem{lemma}[lemma]{Lemma}
\aliascntresetthe{lemma}

\newaliascnt{corollary}{theorem}
\newtheorem{corollary}[corollary]{Corollary}
\aliascntresetthe{corollary}

\theoremstyle{definition}

\newaliascnt{definition}{theorem}

\aliascntresetthe{definition}

\newaliascnt{remark}{theorem}

\aliascntresetthe{remark}

\newaliascnt{example}{theorem}
\newtheorem{example}[example]{Example}
\aliascntresetthe{example}

\newcommand{\Sp}{\mathcal S}

\newcommand{\U}{\mathcal U}
\newcommand{\V}{\mathcal V}

\newcommand{\e}{\mathrm e}

\newcommand{\N}{\mathbb N}
\newcommand{\HH}{\mathcal H}
\newcommand{\LL}{\mathcal L}
\newcommand{\Pp}{\mathcal P}
\newcommand{\Rr}{\mathcal R}
\newcommand{\Be}{\mathcal B}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\In}{\operatorname{in}}
\newcommand{\Out}{\operatorname{out}}
\newcommand{\lo}[1]{\left\lfloor #1\right\rfloor_{S}}
\newcommand{\hi}[1]{\left\lceil #1\right\rceil_{S}}
\title{The sharp cutoff for the Erd\H{o}s sum\\ of a primitive set}
\author{Mark Kim\thanks{\small{Corresponding author e-mail: m7db@mail.ru}}\\\small{Independent researcher}\\[0.5ex]}
\date{December 28, 2026}
\begin{document}
\maketitle

\begin{abstract}
I determine the least integer $B$ such that every primitive set
$A\subseteq[B,\infty)$ satisfies $\sum_{a\in A}1/(a\log a)<1$.
It is $9$. More precisely, if $\min A\ge9$ and $\U(A)$ denotes the
set of positive multiples of members of $A$, I prove
\[
 \sum_{a\in A}\frac1{a\log a}
 +2\cdot10^{-5}\sum_{a\in A}\frac1{a(\log a)^2}
 +10^{-7}\sum_{n\in\U(A)}\frac1{n(\log n)^2}\le1.
\]
The integers with exactly three prime factors, counted with
multiplicity, have least element $8$ and Erd\H{o}s sum greater than one.
For every real $x>8$ the supremum of the sums on $[x,\infty)$ is one
and is not attained. I construct a flow on the divisibility order,
separating the primes up to $17$ from the remaining primes.
Bernstein polynomials reduce the conditions on an unbounded interval
to finitely many networks. The proof of the deficit estimate uses
the surplus of this flow on all multiples, not just on $A$.
The appendices give the full coefficient table and instructions
for running the \href{https://github.com/marik-11/primitive_set_cutoff}{verification code}.
\end{abstract}



\section{Introduction}

A set of positive integers is primitive if no two distinct members
are comparable under divisibility. For a set $A$ of integers greater
than one, write
\[
 w(n)=\frac{1}{n\log n},\qquad b(n)=\frac{1}{n(\log n)^2},
 \qquad f(A)=\sum_{a\in A}w(a).
\]
All logarithms are natural and $\N=\{1,2,\ldots\}$. For real $x\ge2$ put
\[
 F(x)=\sup\{f(A): A\subseteq [x,\infty)\cap\N,\ A\text{ primitive}\}.
\]
In their solution of Erd\H{o}s problem \#1196,
\citet[Theorem~1.1]{chains} proved $F(x)\le 1+O(1/\log x)$.
Their Remark~4.1 records Nat Sothanaphan's refinement to
$1+\gamma/\log x+O(1/\log^2 x)$, where $\gamma$ is Euler's constant.
Neither estimate decides whether $F(x)$ can exceed one for arbitrarily
large $x$. There are two questions about the endpoint. For which $x$ is
$F(x)=1$? When equality holds, can a primitive set attain it?

Let $B_*$ be the least integer $B\ge2$ such that $f(A)<1$ for every
primitive $A\subseteq[B,\infty)$. The following theorem gives the cutoff
and a lower bound for the deficit. Write
\[
 \U(A)=\{n\in\N:a\mid n\text{ for some }a\in A\}.
\]
Each multiple is counted just once, regardless of how many elements
of $A$ divide it.

\begin{theorem}\label{main}
If $A$ is a primitive set of integers at least $9$, then
\begin{equation}\label{quantitative}
  f(A)+2\cdot10^{-5}\sum_{a\in A}b(a)
       +10^{-7}\sum_{n\in\U(A)}b(n)\le1.
\end{equation}
In particular $B_*=9$. For every real $x>8$, $F(x)=1$ and the supremum
is not attained. For $2\le x\le8$, $F(x)>1$.
\end{theorem}

Write $\Omega(n)$ for the number of prime factors of $n$ counted with
multiplicity, and put $\N_k=\{n:\Omega(n)=k\}$. Each $\N_k$ is
primitive and $\min\N_k=2^k$. By \citet[Theorem~2]{almost},
$f(\N_k)\to1$. Hence no positive constant depending on $x$ alone
can bound $1-f(A)$ from below. The dependence on $A$ in
\eqref{quantitative} gives a necessary condition on sets approaching
the supremum.

\begin{corollary}\label{escape}
For a nonempty primitive set $A\subseteq[9,\infty)$ with $a_0=\min A$,
\begin{equation}\label{minbound}
  1-f(A)\ge \frac{2\cdot10^{-5}}{a_0(\log a_0)^2}
                +\frac{10^{-7}}{a_0\log a_0}.
\end{equation}
If $A_j$ are nonempty primitive sets of integers at least $9$ and
$f(A_j)\to1$, then $\min A_j\to\infty$.
\end{corollary}
\begin{proof}
All $ja_0$ belong to $\U(A)$, and $b$ is decreasing on $(1,\infty)$.
Consequently
\[
 \sum_{n\in\U(A)}b(n)\ge\sum_{j\ge1} b(ja_0)
 \ge\int_1^\infty b(ta_0)\dd t=w(a_0).
\]
This proves \eqref{minbound} by \eqref{quantitative}. If $A_j$
meets $[9,Y]$, its deficit is at least
$2\cdot10^{-5}b(Y)+10^{-7}w(Y)$, which proves the second assertion.
\end{proof}

\subsection{The choice of coordinates}
In a downward von Mangoldt chain the step from $n$ to $n/p^j$ with
$j\ge2$ skips the intermediate divisors. This affects the mass
available at small integers. For instance, a step from $48$ to $12$
cannot also supply $24$. The effect of such jumps on the error term
is discussed by \citet[Remark~4.1]{chains}.

I use the factorization
\begin{equation}\label{split}
 \Pp=\{2,3,5,7,11,13,17\},\qquad d_0=\prod_{p\in\Pp}p,\qquad
 n=sm,\quad s\in\Sp,\quad m\in\Rr,
\end{equation}
where $\Sp$ is the set of positive integers supported on $\Pp$ and
$\Rr=\{m\in\N:(m,d_0)=1\}$. Both sets contain $1$. I call $s$ the
smooth part and $m$ the rough part. The factorization is unique.
I use prime-power jumps in the rough part. In the smooth part I
choose the transfers between divisors by solving finite flow problems.

The boundary between the two regions is $M=2981$, the least integer
greater than $\exp(8)$. An integer $sm$ is high if $m\ge M$ and low
otherwise. I denote these two regions by $\HH$ and $\LL$, respectively.
The flow at a high integer must both cover its weight
and supply transfers to proper divisors. A primitive set can use the
weight at that integer only if it uses none of the proper divisors.
This is why the local constraint in \cref{finite} involves the maximum
of two quantities.

The high region supplies the low region through the first edge across
$m=M$. In the low region I group large smooth parts along sequences
$s,2s,4s,\ldots$. The grouping is chosen so that an entire sequence
is available whenever a member of the primitive set lies beyond the
finite network. This last point is needed even for sets with bounded
rough part.

The distinction between the weights $w$ and $b$ is important here.
At a high vertex the incoming mass exceeds both the required weight
and the outgoing mass. The latter excess contributes to the deficit
even when the vertex is not in $A$. I use this observation in
\cref{deficit} to obtain the sum over $\U(A)$ in \eqref{quantitative}.

\section{Flows on the divisibility order}\label{flowsection}

\subsection{A finite criterion}
For a finite set $E$ of positive integers assign real supplies $a_i$
and nonnegative demands $d_i$ to the elements $i$ of $E$. Supplies
may be negative. Put $a_i^+=\max(a_i,0)$ and $a_i^-=\max(-a_i,0)$.

\begin{lemma}\label{finite}
Make two vertices $X_i,Z_i$ for each $i\in E$, together with a source
$\sigma$ and a sink $\omega$. Let $H=\sum_{i\in E}(d_i+a_i^-)$.
The edges and their capacities are
\[
\begin{array}{c|c}
\text{edge} & \text{capacity}\\ \hline
 \sigma\to X_i & a_i^+\\
 X_i\to\omega & d_i+a_i^-\\
 \sigma\to Z_i & d_i\\
 X_i\to Z_i & H\\
 Z_i\to X_{i/p}\quad(p\mid i\text{ prime},\ i/p\in E) & H .
\end{array}
\]
The last two capacities may be increased. If a flow of value $H$
exists, there are nonnegative transfers on the edges $i\to i/p$
with incoming and outgoing totals $I_i,V_i$ such that
\begin{equation}\label{local}
               a_i+I_i\ge\max(d_i,V_i) \qquad(i\in E).
\end{equation}
\end{lemma}

\begin{proof}
Take the amount on $Z_i\to X_{i/p}$ as the transfer on $i\to i/p$.
Every sink edge is saturated. If the flow from $X_i$ to $Z_i$ is $z_i$,
conservation at $X_i$ gives $a_i+I_i\ge d_i+z_i$. Conservation at
$Z_i$ gives $V_i\le d_i+z_i$.
\end{proof}

I use this criterion with integer capacities. For $D=10^{14}$,
a test with supply $\lfloor Da_i\rfloor$ and demand $\lceil Dd_i\rceil$
suffices for \eqref{local} after division of the transfers by $D$.
The same is true with any smaller supply or larger demand.

For a fixed primitive set $A$ abbreviate $\U(A)$ to $\U$.
Every edge from a multiple to a divisor that ends in $\U$ starts in
$\U$. Every proper divisor of a member of $A$ lies outside $\U$.

\begin{corollary}\label{finiteU}
Under the hypotheses of \cref{finite},
\begin{equation}\label{finitecut}
       \sum_{i\in A\cap E}d_i\le\sum_{i\in\U\cap E}a_i .
\end{equation}
\end{corollary}
\begin{proof}
Sum \eqref{local} on $\U\cap E$, keeping $d_i$ on $A\cap E$ and $V_i$
elsewhere. Every incoming transfer in the sum starts at a vertex of
$(\U\setminus A)\cap E$. Thus the total incoming amount is at most
the sum of the retained $V_i$.
\end{proof}

\subsection{The boundary at infinity}

Consider nonnegative transfers from high integers to proper divisors.
The target can be high or low. Write $\In(n)$ for the incoming amount
and $\Out(n)$ for the outgoing amount, with $\Out(n)=0$ on low integers.
For $Y\ge M$ let $B(Y)$ be the sum of the transfers from rough parts
greater than $Y$ to rough parts at most $Y$.

\begin{lemma}\label{infinite}
Suppose $\In(n)\ge\Out(n)$ at all high integers, and both totals
are summable over $s\in\Sp$ for every fixed rough part $m$. If
$B(Y)\to1$, then
\begin{equation}\label{cut}
 \sum_{\substack{a\in A\\a\ {\rm high}}}\In(a)
   +\sum_{\substack{n\in\U\\n\ {\rm low}}}\In(n)\le1 .
\end{equation}
More precisely, one may add
\begin{equation}\label{excess}
 \sum_{n\in(\U\setminus A)\cap\HH}
       \bigl(\In(n)-\Out(n)\bigr)
\end{equation}
to the left side of \eqref{cut}.
\end{lemma}

\begin{proof}
Set $T_Y=\{sm\in\U:M\le m\le Y\}$. In the expression
\[
 \sum_{n\in T_Y}\In(n)-\sum_{n\in T_Y\setminus A}\Out(n)
\]
the terms on $T_Y\setminus A$ have nonnegative net contribution.
The expression is therefore at least $\sum_{a\in A\cap T_Y}\In(a)$.
On the other hand, all transfers within $T_Y$ cancel since none
starts at a member of $A$. Transfers into $T_Y$ from outside come
from rough parts greater than $Y$ and total at most $B(Y)$.
Every transfer from $T_Y$ to a low member of $\U$ is subtracted.
Consequently
\[
 \sum_{a\in A\cap T_Y}\In(a)
 +\sum_{n\in T_Y\setminus A}\bigl(\In(n)-\Out(n)\bigr)
 +\sum_{\substack{n\in\U\\n\ {\rm low}}}
       \sum_{j\in T_Y}\operatorname{flow}(j,n)\le B(Y).
\]
The cancellations are legitimate by summability at each rough part.
All three sums increase to the terms in \eqref{cut} and \eqref{excess} as $Y\to\infty$, since a
transfer ending in $\U$ must start in $\U$.
\end{proof}

\section{A prime-power estimate}\label{prime}

From now on $q$ ranges over powers $p^j$ with $p>17$ prime and $j\ge1$.
Write
\[
 a_q=\frac{\log p}{q},\qquad
 G(z)=\sum_{\log q\le z}a_q,\qquad Q=40000.
\]
For a real $u$ put $u_+=\max(u,0)$. I use a rational $\alpha$
specified in \cref{logs} satisfying
\begin{equation}\label{shift}
 0\le \alpha-\left(G(\log Q)+0.580716+
                   \sum_{p\in\Pp}\frac{\log p}{p-1}\right)<10^{-28},
 \qquad 10.6006<\alpha<10.6007 .
\end{equation}

\begin{lemma}\label{primebound}
For $z\ge\log Q$,
\begin{equation}\label{dist}
 0\le G(z)-G(\log Q)-(z-\alpha)_+\le0.012 .
\end{equation}
In particular, $G(z)=z+O(1)$ for $z\ge0$.
\end{lemma}

\begin{proof}
Put $L(y)=\sum_{n\le y}\Lambda(n)/n$. The corollary to
Theorem~1.1 of \citet{ramare} gives
\[
 |L(y)-\log y+\gamma|\le
 \begin{cases}
 1.31/\sqrt y& (1\le y\le10^{10}),\\
 1.833/\log^2 y& (y>10^{10}).
 \end{cases}
\]
For $y\ge200000$ the applicable error is less than $0.0035$.
For $Q\le y\le200000$ I check $L(y)\ge\log y-0.580716$
immediately before every prime-power jump and at the right endpoint,
as described in \cref{logs}. Since $\gamma<0.577216$, the same lower
bound holds for all $y\ge Q$. Subtracting the full series
$\sum_{p\in\Pp}(\log p)/(p-1)$ gives $G(z)-G(\log Q)\ge z-\alpha$.
The left side is nonnegative.

For $y\ge Q$ the error in the estimate for $L(y)$ is at most $0.00655$.
The tail of the series for each removed prime $p$ is bounded by
$p\log p/((p-1)Q)$, by summing from the first power greater than $Q$.
The sum of these bounds is less than $0.001$. Thus
\[
 G(z)-G(\log Q)-(z-\alpha)
 \le 0.580716-\gamma+0.00655+0.001+10^{-28}<0.012 ,
\]
using $\gamma>0.577215$. Replacing $z-\alpha$ by its positive part
can only decrease the left side.
\end{proof}

\begin{lemma}\label{kernel}
Suppose $P$ is continuously differentiable on $[l+\log Q,\infty)$,
with $P(u)=O(u^{-2})$ and $P'(u)=O(u^{-3})$ at infinity. Then
\begin{equation}\label{tail}
 \sum_{q>Q}a_qP(l+\log q)
 \ge \int_{l+\alpha}^\infty P(u)\dd u
       -0.012\int_{l+\log Q}^\infty(P'(u))_+\dd u .
\end{equation}
\end{lemma}
\begin{proof}
Write $E(z)$ for the middle expression in \eqref{dist}.
It vanishes at $\log Q$, since $\alpha>\log Q$. Subtract the first
integral from the sum and integrate by parts. The result is
$-\int_{\log Q}^\infty E(z)P'(l+z)\dd z$. Apply \cref{primebound}.
\end{proof}

\section{The flow for large rough parts}\label{high}

Put
\[
  \eta=10^{-5},\qquad
  w_\eta(n)=\frac{1}{n\log n}+\frac{\eta}{n(\log n)^2}.
\]
I will construct a flow satisfying the hypotheses of \cref{infinite}
and $\In(sm)\ge w_\eta(sm)$ for $m\ge M$. I use $w_\eta$ as an
intermediate weight. The final estimate will retain more of the
incoming mass.

\subsection{The horizontal transfers}\label{profiles}

Use the Bernstein basis $\Be_{n,j}(x)=\binom nj x^j(1-x)^{n-j}$.
For $s\in\Sp$ let $\rho(s)=s$ if $s<4096$. Otherwise $\rho(s)$ is
the greatest member of
\[
       \V=\{4096,8192,16384,32768,65536\}
\]
not exceeding $s$. Thus there are $610+5$ representatives.
For each $s$ use the row indexed by $\rho(s)$ in \cref{data}.
The first coefficient is $b_{s0}=1$, and the other coefficients
are obtained by dividing the five entries in that row by $10^{10}$.
Define
\begin{equation}\label{poly}
 g_s(x)=\sum_{j=0}^5 b_{sj}\Be_{5,j}(x)=\sum_{i=0}^5 c_{si}x^i,
 \qquad
 P_s(u)=\frac{g_s(14/(u+6))}{(u+6)^2}\quad(u\ge8).
\end{equation}
The common value $g_s(0)=1$ will determine the mass at infinity.

\begin{lemma}\label{monotone}
The functions $P_s$ are positive. They are decreasing on $[8,\infty)$
for $s\ne8$. The function $P_8$ decreases where $14/(u+6)\le3/5$.
Moreover $|2g_8(x)+xg_8'(x)|\le6$ on $[0,1]$.
\end{lemma}
\begin{proof}
Write $x=14/(u+6)$. Then
\[
 -P_s'(u)=\frac{2g_s(x)+xg_s'(x)}{(u+6)^3}.
\]
The coefficient of $\Be_{5,j}$ in the numerator is
$h_{sj}=(j+2)b_{sj}-jb_{s,j-1}$, with the second term omitted at $j=0$.
The integer table gives $0<b_{sj}\le4$, and all the $h_{sj}$ are
positive for $s\ne8$. In row 8 their absolute values are at most 6.
To test row 8 on $[0,3/5]$, start with the row of $h_{8j}$ and
successively replace each adjacent pair $(a,b)$ by $(2a+3b)/5$.
The first entries of the six successive rows, including the initial
one, are positive. They are the Bernstein coefficients after the
substitution $x=3t/5$, by the binomial theorem.
\end{proof}

Let $m\ge M$, $l=\log m$ and $x=14/(l+6)$. For every $q=p^j\mid m$
send mass
\begin{equation}\label{horizontal}
   \frac{\log p}{sm}P_s(l) \quad\text{from }sm\text{ to }sm/q .
\end{equation}
This includes edges ending in the low region. The outgoing and
incoming horizontal masses at $sm$ are respectively
\[
 \frac{lP_s(l)}{sm},\qquad
 \frac{1}{sm}\sum_q a_qP_s(l+\log q).
\]
Indeed $\sum_{q\mid m}\log p=\log m$, with one term for each
prime power dividing $m$, and all $mq$ are high rough parts.

Multiply these masses and the weight by $sm(l+6)^2$ and subtract
$l+6$. The following three functions give a lower bound for the
incoming horizontal mass, the exact outgoing horizontal mass and
an upper bound for $w(sm)$ in these units. More precisely,
\begin{align}
 J_s(x)&=(l+6)^2\left(\sum_{q\le Q}a_qP_s(l+\log q)
                 +\int_{l+\alpha}^\infty P_s(u)\dd u\right)-(l+6),
                 \label{J}\\
 O_s(x)&=14\frac{g_s(x)-1}{x}-6g_s(x),\label{O}\\
 W_s(x)&=\frac{6-\log\rho(s)}{1-(6-\log\rho(s))x/14}.\label{W}
\end{align}
For \eqref{J}, the error integral in \eqref{tail} vanishes even
for $s=8$, since $14/(14+\log Q)<3/5$. For \eqref{W}, use
$\log s\ge\log\rho(s)$. All three functions extend continuously
to $x=0$.

\subsection{The vertical transfers}

I use arrays $j_{sr},o_{sr},w_{sr}$ for $0\le r\le96$, defined by
the arithmetic in \cref{uniform}. Let $\widehat J_s,\widehat O_s,
\widehat W_s$ be their respective degree 96 Bernstein sums. The
arrays are constant on each class of $\rho$. The estimates proved in
\cref{enclosure} are
\begin{equation}\label{approx}
 J_s\ge \widehat J_s+\delta,\qquad
 O_s\le \widehat O_s-\delta,\qquad
 W_s\le \widehat W_s-\delta,\qquad
 \delta=2\cdot10^{-5}-10^{-9}
\end{equation}
on the whole interval $[0,1]$.

\begin{proposition}\label{coeffflow}
For each $r$ there are nonnegative transfers on the smooth parts,
to proper divisors, with finite support and incoming and outgoing
amounts $I_{sr},V_{sr}$ satisfying
\begin{equation}\label{coeff}
 j_{sr}+sI_{sr}\ge\max(w_{sr},o_{sr}+sV_{sr})
                   \qquad(s\in\Sp).
\end{equation}
\end{proposition}

\begin{proof}
Fix $r$ and put $u_s=j_{sr}-o_{sr}$ and $e_s=(w_{sr}-o_{sr})_+$.
It suffices to obtain
\begin{equation}\label{vertineq}
             u_s/s+I_{sr}\ge\max(e_s/s,V_{sr}).
\end{equation}
For $v\in\V$ the finite tests give $u_v\ge e_v$. For
$4096\le s<2^{24}$ define $\pi(s)$ by repeatedly dividing by the
largest remaining prime factor until the result is below $4096$.
Send $u_s/s$ to $\pi(s)$. Send nothing from $s\ge2^{24}$.
These choices establish \eqref{vertineq} for every $s\ge4096$.

For $S=10^{36}$ let $\lo{y}=\lfloor Sy\rfloor/S$ and
$\hi{y}=\lceil Sy\rceil/S$. For a smooth part $t<4096$, the amount
just received is at least
\begin{equation}\label{credits}
 C_{tr}=\sum_{v\in\V}
 \lo{u_v\sum_{\substack{s\in\Sp,\ 4096\le s<2^{24}\\
                       \rho(s)=v,\ \pi(s)=t}}\lo{1/s}} .
\end{equation}
On the 610 smooth parts below $4096$ apply \cref{finite} with the
integer data
\begin{equation}\label{highinstance}
 a_t=\lfloor D(u_t/t+C_{tr})\rfloor,\qquad
 d_t=\lceil D e_t/t\rceil.
\end{equation}
All 97 networks admit flows saturating the sink edges. I describe
the tests and give the totals in \cref{audit}. Divide the resulting
transfers by $D$ and add the transfers from the larger smooth parts.
The lower bound \eqref{credits} and \eqref{local} give \eqref{vertineq}.
\end{proof}

For $n=sm\in\HH$ put
\begin{equation}\label{hweight}
 h(n)=\frac{1}{n(\log m+6)^2}.
\end{equation}

\begin{proposition}\label{highweight}
There is a choice of vertical transfers $sm\to tm$, $t\mid s$,
$t<s$, for every $m\ge M$ such that
\[
  \In(sm)\ge\max\{\Out(sm),w(sm)\}+2\delta h(sm)
          \ge\max\{\Out(sm),w_\eta(sm)\}.
\]
\end{proposition}

\begin{proof}
For fixed $m$ take the sum of the transfers in \cref{coeffflow}
with multipliers $\Be_{96,r}(x)/(m(l+6)^2)$. In the units of
\eqref{J}--\eqref{W}, \eqref{coeff} gives
\[
 \widehat J_s+s\sum_r I_{sr}\Be_{96,r}(x)
 \ge
 \max\left(\widehat W_s,\,
      \widehat O_s+s\sum_r V_{sr}\Be_{96,r}(x)\right).
\]
The true incoming horizontal term is at least
$\widehat J_s+\delta$, whereas the outgoing horizontal term and
the weight are bounded above by $\widehat O_s-\delta$ and
$\widehat W_s-\delta$, respectively, by \eqref{approx}.
Thus the margin is $2\delta$ in each comparison. Restoring the
subtracted term $l+6$ and dividing by $sm(l+6)^2$ gives
\begin{equation}\label{highgap}
 \In(sm)-\Out(sm)\ge 2\delta h(sm),\qquad
 \In(sm)-w(sm)\ge 2\delta h(sm).
\end{equation}
Since $\log(sm)\ge l\ge8$,
\[
  2\delta\left(\frac{\log(sm)}{l+6}\right)^2
    \ge 2\delta\left(\frac{8}{14}\right)^2>\eta.
\]
Together with \eqref{highgap} this proves the proposition.
\end{proof}

\subsection{The mass entering from infinity}

\begin{lemma}\label{limit}
The flow just constructed satisfies the summability and limit
hypotheses of \cref{infinite}.
\end{lemma}
\begin{proof}
Vertical transfers have finite support for each fixed $m$. The
horizontal amounts are summable over $s$ by \cref{primebound},
the finiteness of the list of profiles, and
\[
       R=\sum_{s\in\Sp}\frac1s
              =\prod_{p\in\Pp}(1-1/p)^{-1}<\infty .
\]
This also proves summability of the incoming amounts at low rough
parts, since the incoming sum there is restricted to $mq\ge M$.
Only horizontal edges cross the boundary at $Y\ge M$, so
\begin{equation}\label{mass}
 B(Y)=\sum_{s\in\Sp}\frac1s
      \sum_{\substack{m\in\Rr\\m\le Y}}\frac1m
      \sum_{mq>Y}a_qP_s(\log(mq)).
\end{equation}
Put $z_0=\log(Y/m)$. Integrating against $\dd(G(z)-z)$ on
$(z_0,\infty)$ and using $G(z)-z=O(1)$ bounds the difference
between the inner sum and $\int_{\log Y}^\infty P_s(u)\dd u$ by
\[
 O\left(P_s(\log Y)+\int_{\log Y}^\infty |P_s'(u)|\dd u\right)
       =O((\log Y)^{-2}).
\]
This estimate is uniform in $m$ and $s$. Since $g_s(0)=1$, the
integral is $1/\log Y+O((\log Y)^{-2})$. Inclusion-exclusion over
the divisors of $d_0$ gives
$\sum_{m\le Y,\ m\in\Rr}1/m=R^{-1}\log Y+O(1)$.
Substitution in \eqref{mass} gives $B(Y)=1+O(1/\log Y)$.
\end{proof}

\section{Small rough parts}\label{low}

\subsection{The mass supplied by the high region}

Fix $m\in\Rr$ with $m<M$ and put $l=\log m$. At a low vertex the
only incoming transfers are those in \eqref{horizontal} from $smq$
with $mq\ge M$. For $(s,m)\ne(8,1)$ let $L_s(m)$ be the lower
approximation, specified in \cref{lowarith}, to
\begin{equation}\label{lowexpr}
 \sum_{\substack{q\le Q\\mq\ge M}}a_qP_s(l+\log q)
     +\int_{l+\alpha}^\infty P_s(u)\dd u
     -\frac{\mathbf 1_{s=8}}{25000}.
\end{equation}
Set $L_8(1)=0$. This loses nothing on a set supported on $[9,\infty)$,
since $8$ cannot be a multiple of an element of such a set.

\begin{lemma}\label{lowin}
For every low vertex $sm$,
\begin{equation}\label{lowbound}
                    \In(sm)\ge\frac{L_s(m)}{sm}\ge0 .
\end{equation}
\end{lemma}

\begin{proof}
Nonnegativity is a finite check on the representatives. As $Q>M$,
all $q>Q$ satisfy $mq\ge M$. Thus for $s\ne8$ the result follows
from \cref{kernel,monotone}. Suppose $s=8$ and $m>1$. Then $m\ge19$,
and $x=14/(u+6)<0.72$ whenever $u\ge\log(mQ)$.
As a function of $x$ the profile is $x^2g_8(x)/196$, whose derivative
is $x(2g_8(x)+xg_8'(x))/196$. Since $x$ decreases with $u$,
the positive variation in $u$ comes from the interval $0.6<x<0.72$.
The loss in \eqref{tail} is at most
\[
  0.012\int_{0.6}^{0.72}\frac{6x}{196}\dd x
 \le 0.012\cdot\frac{6\cdot0.72\cdot0.12}{196}<\frac1{25000}.
\]
This accounts for the subtraction in \eqref{lowexpr}.
\end{proof}

\subsection{A projection along powers of two}
Set $Z=8192$. Define $\tau(s)$ for $s\in\Sp$ by the following rule.
Start at $t=s$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item While $t\ge Z$ and $t$ is even, divide $t$ by $2$.
\item While $t\ge Z$, divide $t$ by the largest prime divisor
$p$ for which $t/p\ge2048$. If there is no such prime, divide by
the smallest prime divisor of $t$.
\end{enumerate}
The output $t=\tau(s)$ is a divisor of $s$ below $Z$.
The map fixes $s<Z$. For every $s\ge Z$ it satisfies
\begin{equation}\label{ray}
                 \tau(2^js)=\tau(s)\qquad(j\ge0),
\end{equation}
since the first step removes at least the $j$ extra factors of two.

\begin{example}
For $s=12288=3\cdot2^{12}$ the first step gives $\tau(s)=6144$.
Every $2^js$ has the same image. If $12288m\in A$, then $6144m$
is outside $\U$. Consequently no transfer assigned to $6144m$ can
have been counted in the sum over $\U$ in \eqref{finitecut}.
\end{example}

\begin{proposition}\label{lowprop}
For every primitive $A\subseteq[9,\infty)$,
\[
 \sum_{a\in A\cap\LL} w_\eta(a)
 \le (1+\eta)\sum_{a\in A\cap\LL}w(a)
 \le\sum_{\substack{n\in\U\\ n\ {\rm low}}}\In(n).
\]
\end{proposition}

\begin{proof}
Let
\[
 E=\{tm\ge9:t\in\Sp,\ t<Z,\ m\in\Rr,\ m<M\}.
\]
There are 858 choices of $t$ and 536 choices of $m$ before excluding
the integers from 1 to 8. For $tm\in E$ define
\begin{equation}\label{lowcredits}
 A_{tm}=\frac1m\sum_{\substack{s\in\Sp,\ s<2^{24}\\\tau(s)=t}}
                      L_s(m)\lo{1/s}.
\end{equation}
The test in \cref{audit} verifies the hypothesis of \cref{finite}
on $E$ with supply
$\lfloor D A_{tm}\rfloor$ and demand
\begin{equation}\label{lowd}
 d_{tm}=1+\left\lfloor
       \frac{D(1+\eta)}{tm(\ell_-(t)+\ell_-(m))}
             \right\rfloor ,
\end{equation}
where $\ell_-$ denotes the lower logarithm bound of \cref{logs}.
Since $\log(tm)>1$, the demand divided by $D$ exceeds
$(1+\eta)w(tm)\ge w_\eta(tm)$. By \cref{finiteU},
\begin{equation}\label{paid}
       (1+\eta)\sum_{a\in A\cap E} w(a)
       \le\sum_{tm\in\U\cap E} A_{tm}.
\end{equation}
On expanding \eqref{lowcredits}, each term on the right is covered
by \eqref{lowbound} at a multiple $sm$ of $tm$. Each $sm$ has a unique image $\tau(s)m$,
so there is no duplication.

It remains to consider $sm\in A$ with $m<M$ and $s\ge Z$.
The test in \cref{lowarith} gives
\begin{equation}\label{raytest}
 \log(vm)\sum_{j=0}^{11}2^{-j}L_{2^jv}(m)>1+\eta
 \quad(v=8192,16384,32768,65536).
\end{equation}
Take $v=\rho(s)$. For every $j$ the equality
$\rho(2^js)=\rho(2^jv)$ implies $L_{2^js}(m)=L_{2^jv}(m)$.
Since $s\ge v$, \eqref{raytest} and \eqref{lowbound} give
\[
 \sum_{j=0}^{11}\In(2^jsm)
       \ge\frac1{sm}\sum_{j=0}^{11}2^{-j}L_{2^js}(m)
       >(1+\eta)w(sm)\ge w_\eta(sm).
\]
The entire sum is available. Indeed, $\tau(s)m$ is a proper divisor
of $sm\in A$, hence outside $\U$. By \eqref{ray} none of these
twelve terms was used in \eqref{paid}. Two such sequences starting at
distinct members of $A$ cannot intersect, since an intersection
would make one starting point divide the other. The claim follows
by summing these disjoint contributions.
\end{proof}

\section{The deficit on the set of multiples}\label{deficit}

An immediate consequence of \cref{infinite,highweight,limit,lowprop}
is the intermediate estimate
\begin{equation}\label{intermediate}
 f(A)+10^{-5}\sum_{a\in A}b(a)=\sum_{a\in A}w_\eta(a)\le1.
\end{equation}
Indeed, the high terms of \eqref{cut} dominate the corresponding
$w_\eta$ terms and \cref{lowprop} treats the low terms. To prove
\eqref{quantitative} I use both inequalities in \eqref{highgap}.

\begin{lemma}\label{reslemma}
For every primitive set $A\subseteq[9,\infty)$,
\begin{equation}\label{reserve}
 1-f(A)\ge \eta\sum_{a\in A\cap\LL} w(a)
              +2\delta\sum_{n\in\U\cap\HH}h(n).
\end{equation}
\end{lemma}
\begin{proof}
Retain \eqref{excess} in \cref{infinite}. On $A\cap\HH$ the
incoming amount is at least $w+2\delta h$; on the remaining high
members of $\U$ the net contribution is at least $2\delta h$.
It follows that
\[
 \sum_{a\in A\cap\HH}w(a)+2\delta\sum_{n\in\U\cap\HH}h(n)
    +\sum_{n\in\U\cap\LL}\In(n)\le1.
\]
The last sum is at least $(1+\eta)\sum_{a\in A\cap\LL}w(a)$ by
\cref{lowprop}. Subtracting $f(A)$ proves \eqref{reserve}.
\end{proof}

\subsection{A lower bound for a prime sum}

To compare the high and low parts of $\U$, I use multiplication by a
prime large enough to be recovered uniquely from the product.

\begin{lemma}\label{primesum}
With $M=2981$ one has
\begin{equation}\label{sumprime}
 \sum_{p\ge M}\frac{1}{p(\log p+6)^2}>0.003 ,
\end{equation}
where the sum is over primes.
\end{lemma}
\begin{proof}
Recall $L(y)=\sum_{k\le y}\Lambda(k)/k$ from \cref{prime}.
The same corollary of \citet[p.~114]{ramare} gives
$|L(y)-\log y+\gamma|<0.025$ for $y\ge2980$.
When $z\ge\log M$, the terms in $L(\e^z)-L(2980)$ coming from
prime powers of exponent at least two contribute at most
\begin{align*}
 \sum_{p\le54}\frac{p\log p}{(p-1)M}
       +\sum_{n\ge55}\frac{\log n}{n(n-1)}
 &\le \frac{54\cdot8}{M}
        +\frac{55}{54}\frac{1+\log54}{54}<0.25 .
\end{align*}
For $p\le54$ sum the geometric tail starting with the first power
at least $M$, using $p/(p-1)\le2$ and $\log54<4$.
For $p\ge55$ sum from the square onwards, enlarge the sum to all
integers $n\ge55$, and compare with the integral of
$(\log t)/t^2$ from $54$, using $n/(n-1)\le55/54$.
Hence, for $z\ge\log M$,
\[
 \sum_{M\le p\le\e^z}\frac{\log p}{p}
 \ge z-\log2980-0.05-0.25\ge z-9.
\]
By nonnegativity this sum is at least $(z-9)_+$ for all $z\ge0$.
Partial summation against the decreasing function $1/[z(z+6)^2]$
on $[\log M,\infty)$ gives
\[
 \sum_{p\ge M}\frac{1}{p(\log p+6)^2}
 \ge\int_9^\infty\frac{\dd z}{z(z+6)^2}
 =\frac{\log(5/3)}{36}-\frac1{90}>0.003.
\]
Here the final strict inequality follows, for example, from
$\log(5/3)>0.51$.
\end{proof}

\subsection{Two disjointness arguments}

\begin{proof}[Proof of the upper bound in \cref{main}]
Write $T=\sum_{n\in\U\cap\HH}h(n)$, which is finite by
\cref{reslemma}. I split its coefficient in \eqref{reserve} using
\[
 2\delta=39.998\cdot10^{-6}>(31+0.4+8)\cdot10^{-6}.
\]
Each of the three parts will be used once. First, for $n=sm\in\HH$,
\[
 h(n)=\left(\frac{\log n}{\log m+6}\right)^2 b(n)
             \ge(8/14)^2 b(n).
\]
For distinct $a\in A\cap\HH$ the sequences $(2^ja)_{j\ge0}$ are
disjoint by primitivity. They lie in $\U\cap\HH$ and the rough
part is constant along each sequence. Thus
$\sum_{j\ge0} h(2^ja)=2h(a)$, and
\begin{align}
 31\cdot10^{-6}T
  &\ge 62\cdot10^{-6}(8/14)^2\sum_{a\in A\cap\HH} b(a)
   \ge 2\cdot10^{-5}\sum_{a\in A\cap\HH} b(a),\label{usea}\\
 0.4\cdot10^{-6}T
  &\ge 10^{-7}\sum_{n\in\U\cap\HH}b(n).\label{useh}
\end{align}
The second estimate uses the pointwise comparison alone.
For the low members of $A$, $\log a\ge\log9>2$ gives
\begin{equation}\label{uselowa}
 \eta\sum_{a\in A\cap\LL}w(a)\ge2\cdot10^{-5}\sum_{a\in A\cap\LL}b(a).
\end{equation}

It remains to account for $\U\cap\LL$. For each $n=sm\in\U\cap\LL$
and prime $p\ge M$, the integer $np$ belongs to $\U\cap\HH$.
The products are distinct as $(n,p)$ varies: every prime divisor
of $n$ is less than $M$, so $p$ is the unique prime divisor of $np$
at least $M$. The rough part of $np$ is $mp$. If $m=1$, use
$\log n\ge\log9>2.1$. Otherwise $m\ge19$, and for $c=\log p+6>14$
one has
\[
 \frac{\log n}{\log m+c}\ge
 \frac{\log m}{\log m+c}\ge\frac{2.9}{2.9+c}>\frac{2.1}{c}.
\]
Thus in both cases
\[
 \frac{h(np)}{b(n)}
 =\frac{(\log n)^2}{p(\log m+\log p+6)^2}
 \ge \frac{(2.1)^2}{p(\log p+6)^2}.
\]
Injectivity and \cref{primesum} now imply
\begin{equation}\label{useu}
 8\cdot10^{-6}T
 \ge 8\cdot10^{-6}(2.1)^2\cdot0.003
              \sum_{n\in\U\cap\LL}b(n)
 \ge 10^{-7}\sum_{n\in\U\cap\LL}b(n).
\end{equation}
No disjointness between the products in \eqref{useu} and the
sequences in \eqref{usea} is needed, since the two estimates use
different portions of $2\delta T$. Combining
\eqref{usea}--\eqref{useu} with \eqref{reserve} proves
\eqref{quantitative}. All sums used in the comparisons are
nonnegative, so the proof applies to infinite $A$ as well.
\end{proof}

\section{Arithmetic of the certificate}\label{arithmetic}

I describe the finite calculations in enough detail to reconstruct
the networks from the table in \cref{data}. I used linear programming to find the profiles. All checks below use only the displayed integers.

\subsection{Logarithms and the shift}\label{logs}

All fixed point operations in this section use $S=10^{36}$.
For a rational $a/b\ge1$ write $a/b=2^ky$ with $1\le y<2$.
For $1\le z\le2$ set
\[
 T(z)=\sum_{\substack{1\le i\le83\\i\ {\rm odd}}}
       \lo{\frac2i\left(\frac{z-1}{z+1}\right)^i}.
\]
Define
\[
 \ell_-(a/b)=kT(2)+T(y),\qquad
 \ell_+(a/b)=\ell_-(a/b)+43(k+1)/S .
\]
These enclose the logarithm. Each series has 42 roundings and its
remaining tail is at most
$2(1/3)^{85}/(85(1-1/9))<1/S$.

The bounds $0.577215<\gamma<0.577216$ can also be certified
on this grid. For $n=2\,000\,000$ and $H_n=\sum_{j\le n}1/j$ use
\[
 H_n-\log n-1/n<\gamma<H_n-\log n.
\]
These inequalities follow by integral comparison of the harmonic
tail. Bound $H_n$ from below by summing $\lo{1/j}$ and from above
by adding $n/S$ to that sum. The two displayed decimal bounds follow
with $\ell_+$ and $\ell_-$, respectively.

For the finite part of \cref{primebound}, enumerate all prime powers
at most $200000$, including those of the seven small primes.
At a jump $v\ge Q$ check
\[
 \sum_{p^j<v}\lo{\ell_-(p)/p^j}
              \ge \ell_+(v)-0.580716 .
\]
The same test is made at $v=200000$. Between successive jumps the
left side of the desired inequality for $L(y)$ is constant while
$\log y$ increases. A sieve suffices to generate the list.
The shift used throughout the paper is
\begin{align*}
 \alpha&=0.580716+
    \sum_{\substack{q=p^j\le Q\\ p>17}}\hi{\ell_+(p)/q}
     +\sum_{p\in\Pp}\hi{\ell_+(p)/(p-1)}\\
 &=10.600671405131886884744235606285037033 .
\end{align*}
The first sum contains 4239 terms. The logarithm bounds and the
number of roundings give \eqref{shift}.

\subsection{An enclosure for all large rough parts}\label{uniform}

Here I define the arrays used in \cref{coeffflow}. I write the
integral in \eqref{J} explicitly to avoid cancellation at $x=0$.
In the power expansion \eqref{poly}, the contribution per unit of
$c_{si}$ to $J_s$ is
\begin{equation}\label{basis}
 T_i(x)=\sum_{q\le Q}
    \frac{a_qx^i}{(1+x\log q/14)^{i+2}}
 +\begin{cases}
 -\alpha/(1+x\alpha/14)& i=0,\\[2pt]
 \dfrac{14x^{i-1}}{(i+1)(1+x\alpha/14)^{i+1}}&1\le i\le5.
 \end{cases}
\end{equation}
Indeed, for each $i$ the integral of $14^i(u+6)^{-i-2}$ from
$l+\alpha$ to infinity is $14^i/((i+1)(l+\alpha+6)^{i+1})$.
The term $-(l+6)$ has been combined with the integral for $i=0$
using $c_{s0}=1$.

For $z=\log q$ or $\alpha$ expand
\begin{equation}\label{series}
 (1+zx/14)^{-j}
  =\left(\frac{14}{14+z}\right)^j
    \sum_{k\ge0}\binom{j+k-1}{k}
        \left(\frac{z}{14+z}\right)^k(1-x)^k.
\end{equation}
Retain $0\le k\le90$. For the weight in \eqref{W} take
$c=6-\ell_-(\rho(s))$. The expression $c/(1-cx/14)$ increases in
$c$ and therefore bounds $W_s$ from above. For $c\ge0$ use
$c\sum_{k=0}^{90}(cx/14)^k$. For $c<0$ use
\[
            \frac{14c}{14-c}\sum_{k=0}^{90}
                  \left(\frac{-c}{14-c}\right)^k (1-x)^k .
\]
For $i+k\le96$ the coefficient of $\Be_{96,r}$ in $x^i(1-x)^k$
is
\begin{equation}\label{convert}
 B(i,k,r)=\frac{\binom{96-i-k}{r-i}}{\binom{96}{r}},
\end{equation}
with zero for an inadmissible lower index. This follows by multiplying
by $(x+(1-x))^{96-i-k}$. In particular $0\le B(i,k,r)\le1$.

\subsection*{Order of rounding}

The following rules specify the rational numbers used by the verifier.
In \eqref{convert} use $\overline B(i,k,r)=\lo{B(i,k,r)}$.
For a geometric sequence with initial term $u$ and ratio $v$, use
$t_0=\lo{u}$ and $t_{k+1}=\lo{vt_k}$. The ratio itself is rational
and is used exactly.

For the finite sum in \eqref{basis} use $z=\ell_-(q)$,
$a=\lo{\ell_-(p)/q}$ and $(u,v)=(a(14/(14+z))^{i+2},z/(14+z))$.
Let $U_{ik}$ be the sum of the resulting $t_k$ over $q\le Q$.
For the last term of \eqref{basis} let $V_{ik}$ be the corresponding
$t_k$ with
\[
 v=\frac{\alpha}{14+\alpha},\qquad
 u=\left(\frac{14}{14+\alpha}\right)^{i+1}
 \begin{cases}-\alpha & i=0,\\ 14/(i+1)&i>0.\end{cases}
\]
The computed coefficient for $T_i$ is
\begin{align*}
 T_{ir}^*=\sum_{k=0}^{90}\Big\lfloor
   &\binom{i+1+k}{k}U_{ik}\overline B(i,k,r)\\
   &+\binom{i+k}{k}V_{ik}\overline B((i-1)_+,k,r)
      \Big\rfloor_S .
\end{align*}
For $O_s$ the coefficient per unit of $c_{si}$ is taken to be
\[
 O_{ir}^*=14\mathbf 1_{i>0}\overline B((i-1)_+,0,r)
                        -6\overline B(i,0,r).
\]
For the weight use the geometric recurrence just described, with
initial term $c$ and ratio $c/14$ if $c\ge0$, and initial term
$14c/(14-c)$ and ratio $-c/(14-c)$ otherwise. Sum
$\lo{t_k\overline B(k,0,r)}$ in the first case and
$\lo{t_k\overline B(0,k,r)}$ in the second to get $W_{sr}^*$.
Finally take $\lambda=2\cdot10^{-5}$ and set
\begin{equation}\label{arrays}
 \begin{aligned}
 j_{sr}&=\lo{\sum_{i=0}^5 c_{si}T_{ir}^*}-\lambda,\\
 o_{sr}&=\hi{\sum_{i=0}^5 c_{si}O_{ir}^*}+\lambda,\qquad
 w_{sr}=W_{sr}^*+\lambda.
 \end{aligned}
\end{equation}

\begin{lemma}\label{enclosure}
The arrays \eqref{arrays} satisfy \eqref{approx} for $0\le x\le1$.
\end{lemma}

\begin{proof}
All geometric ratios are at most $1/2$ and $j\le7$ in \eqref{series}.
Starting at $k=91$ the ratio of successive terms is bounded by
$(1+6/92)/2$. The omitted series, without its initial prefactor,
is bounded by $3\binom{97}{6}2^{-91}$.
The conversion
\[
 c_{si}=\binom5i\sum_{j=0}^i(-1)^{i-j}\binom ij b_{sj}
\]
gives $\sum_i|c_{si}|\le4\sum_i\binom5i2^i=972$.
Since $\sum_{q\le Q}a_q<11$ and $\alpha<11$, the truncation
error for $J_s$ is at most
$972(11+14)\cdot3\binom{97}{6}2^{-91}<10^{-12}$.
For the geometric expansion of the upper bound for $W_s$ the
corresponding bound is $12\cdot2^{-91}<10^{-12}$.

For the rounding error, all logarithms used here have error less
than $10^{-32}$. Before multiplication by the binomial coefficient,
each term of the geometric recurrence is accurate to $10^{-28}$.
Indeed the initial factor has absolute value below 15. In the finite
sum $a_q<1$, and the derivative of $(14/(14+z))^j$ has absolute
value at most $j/14$ for $z\ge0$. The ratio changes by at most
$10^{-32}$ under the substitution for $\log q$. At each step the
preceding error is at most halved, and the additional error is at
most $16\cdot10^{-32}+1/S$. The rational shift and the rational
upper approximation used for the weight incur only grid rounding.

There are fewer than 5000 terms for each $i,k$ including the integral.
The binomial multipliers are below $2\cdot10^9$. The rounding
of \eqref{convert} costs at most $1/S$ per factor. Consequently
a bound for the coefficient error before the allowance $\lambda$ is
\[
 1000\cdot91\cdot5000\cdot 2\cdot10^9
 (10^{-28}+16/S)+10^6/S<10^{-10}.
\]
The last summand covers the floors after summation and the final
grid rounding. The shorter computations for $O_s$ and the weight
satisfy the same bound. The Bernstein basis is nonnegative and sums
to one, so this also bounds the uniform error of the rounded
polynomials relative to the truncated ones. Including the series
tails still gives an error below $10^{-9}$. The signs in
\eqref{arrays} now give \eqref{approx}. In particular the upward
rounding in $o_{sr}$ is followed by addition of $\lambda$, so
$\widehat O_s-O_s\ge\lambda-10^{-9}=\delta$; this margin is
needed for the first inequality of \eqref{highgap}.
\end{proof}

\subsection{Arithmetic for the low region}\label{lowarith}

For $l=\log m$ the two types of terms contributing to
\eqref{lowexpr}, before multiplication by $c_{si}$, are
\begin{equation}\label{mom}
 \frac{14^ia_q}{(l+\log q+6)^{i+2}},\qquad
 \frac{14^i}{(i+1)(l+\alpha+6)^{i+1}}.
\end{equation}
Only $q\le Q$ with $mq\ge M$ enter the first sum.
For each such $q$, start at $i=0$ with
\[
 t_0^-=\lo{\frac{\lo{\ell_-(p)/q}}{(\ell_+(m)+\ell_+(q)+6)^2}},
 \qquad
 t_0^+=\hi{\frac{\hi{\ell_+(p)/q}}{(\ell_-(m)+\ell_-(q)+6)^2}}.
\]
To pass from $i$ to $i+1$ multiply the lower value by
$14/(\ell_+(m)+\ell_+(q)+6)$ and round down. Multiply the upper
value by $14/(\ell_-(m)+\ell_-(q)+6)$ and round up.
The integral term in \eqref{mom} is evaluated directly with
$\ell_+(m)$ for the lower bound and $\ell_-(m)$ for the upper
bound, rounding outwards. Denote the sums over $q$ with the
integral added by $T_i^-(m),T_i^+(m)$.

For $(s,m)\ne(8,1)$ take
\[
 L_s(m)=
 \lo{\sum_{i=0}^5
   \min\{c_{si}T_i^-(m),c_{si}T_i^+(m)\}}
        -\frac{\mathbf 1_{s=8}}{25000}.
\]
This handles negative power coefficients. The convention $L_8(1)=0$
completes the definition. For all 536 rough parts below $M$ the
calculation gives $L_s(m)\ge0$ on all representatives. The 2144
tests for \eqref{raytest} use the integer comparison
\[
  100000\,\ell_-(vm)\sum_{j=0}^{11}
                \lo{2^{-j}L_{2^jv}(m)}>100001.
\]
Both factors on the left are lower bounds for the corresponding
nonnegative factors in \eqref{raytest}.

\subsection{Checking the flows}\label{audit}

The networks are fully specified by \eqref{highinstance} and
\eqref{lowcredits}--\eqref{lowd} with the construction of
\cref{finite}. For clarity, the following are the steps in the
finite verification.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Generate $\Sp\cap[1,2^{24})$ starting with 1. For each
$p\in\Pp$ in increasing order append $pt$ when $t$ is in the list
and $pt<2^{24}$, also processing the newly appended elements for
the same $p$. Unique factorization gives every required integer once.
Sort the list and associate the rows of \cref{data} with the
representatives in increasing order.
\item For $r=0,\ldots,96$ compute \eqref{arrays}. Check $u_v\ge e_v$
for $v\in\V$, accumulate \eqref{credits} and form
\eqref{highinstance}. For the low network group the smooth parts
according to $(\tau(s),\rho(s))$ before summing \eqref{lowcredits}.
This grouping is exact because $L_s(m)$ depends on $s$ only through
$\rho(s)$.
\item For each instance, factor the vertex labels to generate all
edges for division by a prime that stay in the set. Assign capacity
$10^{17}$ to $X_i\to Z_i$ and $H$ to every division edge.
Check that $H$ and the total source capacity are less than $10^{17}$.
Construct a flow by successive blocking flows in the level graphs
of the residual network.
\item Give each original edge of capacity $c$ a paired reverse edge
of initial capacity zero. Check that the two final residual capacities
are nonnegative and sum to $c$. Check the reverse indices, and sum
initial minus residual capacity over the outgoing entries at each
vertex, including reverse entries. These sums must be $H$ at the
source, $-H$ at the sink and zero elsewhere.
\end{enumerate}

The last step certifies feasibility independently of how the flow
was found. The following table gives the integer sink capacities.
The line for the high region sums over all 97 networks.
\[
 \begin{array}{lrrr}
 \hline
   \text{Region}&\text{Labels per network}&
        \text{Total sink capacity}&\text{Unmet capacity}\\
 \hline
   \text{High}&610&321\,311\,382\,950\,191\,801&0\\
   \text{Low}&459\,880&156\,533\,858\,399\,688&0\\ \hline
 \end{array}
\]
For example, the high networks for $r=0,48,96$ have respective
sink capacities $2\,705\,029\,266\,884\,523$,
$3\,289\,155\,113\,579\,102$ and $4\,087\,296\,025\,850\,189$.
A label denotes an integer $i$ and corresponds to two network
vertices $X_i,Z_i$. These calculations establish the finite assertions
in \cref{coeffflow,lowprop}.

\subsection{A second check of the local inequalities}\label{secondcheck}

I also test the integer instances by a different network. This test
uses the same label, supply and demand files; it does not recompute
the analytic bounds used to produce them. Its final step checks
\eqref{local} directly on the original labels.

For a signed integer supply $a_i$ and a nonnegative integer demand
$d_i$, put $r_i=(d_i-a_i)_+$ and $R_0=\sum_i r_i$. Use the following
capacities, omitting all other edges:
\[
\begin{array}{c|c}
\text{edge}&\text{capacity}\\ \hline
\sigma\to Z_i &\max(a_i,d_i)\\
X_i\to\omega &r_i\\
X_i\to Z_i &R_0\\
Z_i\to X_{i/p}\quad(p\mid i\text{ prime},\ i/p\in E)&R_0.
\end{array}
\]
If the flow value is $R_0$, every $X_i$ receives at least $r_i$,
so $a_i+I_i\ge d_i$. At most $I_i-r_i$ can be forwarded to $Z_i$.
Consequently
\[
 V_i\le\max(a_i,d_i)+I_i-r_i=a_i+I_i.
\]
The second implementation builds level graphs by a reverse search
from the sink. After solving, it extracts only the transfers
$Z_i\to X_j$ between labels, checks nonnegativity and $j\mid i$,
$j<i$, and sums the resulting $I_i,V_i$ afresh. It verifies
$a_i+I_i\ge\max(d_i,V_i)$ at all $97\cdot610=59\,170$
high label occurrences and all $459\,880$ low labels.

\section{Sharpness of the cutoff}\label{sharp}

\begin{proposition}\label{third}
The primitive set $\N_3$ has Erd\H{o}s sum greater than $1.016$.
\end{proposition}

\begin{proof}
The value $f(\N_3)\approx1.0308351$ is reported in
\citet[Figure~2]{lichtman}. I include a lower sum so that the
comparison with one can be checked
with the same integer arithmetic. Write $P(u)=\sum_p p^{-u}$, this
time over all primes. For $u=1+t$ and $t>0$, grouping the products
according to coincidences among their three prime factors gives
\[
 \sum_{\Omega(n)=3}n^{-u}
    =\frac{P(u)^3+3P(u)P(2u)+2P(3u)}6 .
\]
Integrating in $t$ from zero to infinity gives $f(\N_3)$ by
nonnegativity. The integrand is decreasing.

Take $N=64$. The integral test gives
\[
 Z_0(t)=\sum_{n\le N}n^{-u}+\frac{(N+1)^{-t}}{t}\le\zeta(u).
\]
The Euler product and the inequality
$\sum_{j\ge2}p^{-ju}/j\le1/(2p(p-1))$ give
\begin{equation}\label{pzeta}
 P(u)\ge \log Z_0(t)
   -\sum_{p\le N}(-\log(1-p^{-u})-p^{-u})-\frac1{2N}.
\end{equation}
Indeed, summing the bound for $p>N$ over all integers beyond $N$
gives the last term by telescoping. Take the positive part of the
lower bound and keep only $p\le N$ in $P(2u)$ and $P(3u)$.

Start at $t_0=4$ and put $t_{i+1}=\lo{0.99t_i}$ for
$0\le i<1800$. Each interval $[t_{i+1},t_i]$ has positive length.
For $1\le n\le65$ bound $n^{-t_i}$ by writing
$v=t_i\log n/2^{20}$ and using
\[
                 1-v\le\exp(-v)\le1-v+v^2/2 .
\]
For the lower endpoint use $\ell_+(n)$ in the linear term. For
the upper endpoint use $\ell_-(n)$ in the negative linear term
and $\ell_+(n)$ in the square. Round each term outwards and square
the two bounds 20 times, rounding outwards after each squaring.
The initial lower bounds are positive. Divide by $n$ and round
outwards for bounds on $n^{-u}$.

In \eqref{pzeta} evaluate $Z_0$ with lower bounds and downward
rounding, then apply $\ell_-$. The function $-\log(1-z)-z$ is
increasing on $[0,1)$, so an upper bound is
$\ell_+(1/(1-z_+))-z_+$ with $z_+$ the upper bound for $p^{-u}$.
Round $1/(2N)$ upwards. For the other two prime sums square and
cube the lower bounds for $p^{-u}$, rounding down.
Denote the three resulting nonnegative lower bounds, multiplied
by $S$, by $b_i,c_i,d_i$ respectively. The integer test gives
\[
 \left\lfloor
 \frac{1000}{6S^4}\sum_{i=0}^{1799}
 S(t_i-t_{i+1})(b_i^3+3Sb_ic_i+2S^2d_i)
 \right\rfloor=1016 .
\]
This is a lower sum on a proper subinterval of $(0,\infty)$.
The omitted parts have positive integral, giving the strict claim.
\end{proof}

For completeness I give a direct argument for the lower bound on
the supremum. This only requires a limit superior for $f(\N_k)$.
For $0<z<1$ and $u>1$ put
\[
  D_z(u)=\prod_p(1-zp^{-u})^{-1}.
\]
The Euler product gives
\[
 0\le z\log\zeta(u)-\log D_z(u)
   =\sum_p\sum_{j\ge2}\frac{z-z^j}{jp^{ju}}
   \le(1-z)\sum_p\frac1{p(p-1)}\le1-z,
\]
since $z-z^j\le(j-1)(1-z)$. As $\zeta(1+t)\ge1/t$,
nonnegative termwise integration yields
\[
 \sum_{k\ge1}z^k f(\N_k)
 =\int_0^\infty(D_z(1+t)-1)\dd t
 \ge\int_0^1(\e^{-(1-z)}t^{-z}-1)\dd t
 =\frac{\e^{-(1-z)}}{1-z}-1 .
\]
Each fixed $f(\N_k)$ is finite by \eqref{quantitative} after the
removal of the finitely many elements below 9. Multiplying by $1-z$
and letting $z\uparrow1$ shows that $\limsup_k f(\N_k)\ge1$.
Indeed, an eventual upper bound $1-\epsilon$ for these sums would
give an upper limit at most $1-\epsilon$ for the weighted expression.

\begin{proof}[Conclusion of the proof of \cref{main}]
The two deficit terms of \eqref{quantitative} are positive for nonempty
$A$. Thus $f(A)<1$ for every primitive $A$ supported on $[9,\infty)$,
including the empty set. By \cref{third}, the set $\N_3$ with minimum 8
excludes every smaller integer cutoff. This proves $B_*=9$ and
$F(x)>1$ for $2\le x\le8$. If $x>8$, then every integer at least
$x$ is at least 9. On the other hand $\N_k\subseteq[x,\infty)$
for all sufficiently large $k$. The preceding limit superior
therefore gives $F(x)\ge1$, proving equality and nonattainment.
\end{proof}

\clearpage
\appendix
\section{Coefficients of the smooth profiles}\label[appendix]{data}

The left column gives the representative $v=\rho(s)$ from
\cref{profiles}. The remaining columns give $10^{10}b_{vj}$ in
\eqref{poly} for $1\le j\le5$. In every row $b_{v0}=1$. To recover
\texttt{profiles.txt}, replace the first entry of every row by
$10000000000$, preserving the order of the rows.

\begin{center}
\footnotesize
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}rrrrrr@{}}
\hline
$v$ & $10^{10}b_{v1}$ & $10^{10}b_{v2}$ & $10^{10}b_{v3}$ & $10^{10}b_{v4}$ & $10^{10}b_{v5}$\\
\hline
1 & 11714285714 & 13977980698 & 17130585013 & 21630731868 & 30499107217\\
2 & 10706462316 & 11427597150 & 12080325997 & 12522377309 & 11212903997\\
3 & 11559841751 & 13562751130 & 16310079865 & 20052409194 & 26910313545\\
4 & 9807952865 & 9298780026 & 8526798040 & 6116830500 & 4383450357\\
5 & 11484842152 & 13383598220 & 15917598109 & 19447730653 & 25303150964\\
6 & 11458320076 & 13319490823 & 15783321764 & 19231936515 & 24785647273\\
7 & 11436708611 & 13262883347 & 15680997583 & 19039133426 & 24215918446\\
\hline
\end{tabular*}
\end{center}
\clearpage
\noindent\textit{Coefficients of the smooth profiles (continued)}\hfill
$55\le v\le 160$

\begin{center}
\footnotesize
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}rrrrrr@{}}
\hline
$v$ & $10^{10}b_{v1}$ & $10^{10}b_{v2}$ & $10^{10}b_{v3}$ & $10^{10}b_{v4}$ & $10^{10}b_{v5}$\\
\hline
55 & 10925808409 & 11751987035 & 12029479266 & 10014059688 & 7167185491\\
56 & 10418959076 & 9525062775 & 8750007773 & 8036100878 & 5754357765\\
60 & 10440315302 & 10027578309 & 14851288753 & 10182422917 & 15968764818\\
63 & 9360697718 & 9152229924 & 12122954156 & 8782250845 & 6287322032\\
64 & 8190213447 & 10089559499 & 12034863561 & 13268822179 & 15747015428\\
65 & 10836312018 & 12790073184 & 10763494796 & 7192329864 & 17499521755\\
66 & 10862223833 & 12350993850 & 7940319202 & 14170216529 & 17720236332\\
\hline
\end{tabular*}
\end{center}
\clearpage
\noindent\textit{Coefficients of the smooth profiles (continued)}\hfill
$162\le v\le 308$

\begin{center}
\footnotesize
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}rrrrrr@{}}
\hline
$v$ & $10^{10}b_{v1}$ & $10^{10}b_{v2}$ & $10^{10}b_{v3}$ & $10^{10}b_{v4}$ & $10^{10}b_{v5}$\\
\hline
162 & 10688217643 & 8879317470 & 15379692328 & 10826352432 & 8711289670\\
165 & 10547749414 & 9822134320 & 10084314732 & 6739543154 & 4828245110\\
168 & 10449466729 & 8569321079 & 5161592648 & 3457728432 & 2484091737\\
169 & 10874752221 & 12494724832 & 7516834899 & 5027889933 & 3605635669\\
170 & 10911321343 & 11753721705 & 10998293240 & 7348862160 & 15336013523\\
175 & 10405253838 & 11569062747 & 6961437648 & 15559518417 & 12994616271\\
176 & 10227277930 & 8811492864 & 5306895719 & 3554597146 & 2553283675\\
\hline
\end{tabular*}
\end{center}
\clearpage
\noindent\textit{Coefficients of the smooth profiles (continued)}\hfill
$312\le v\le 504$

\begin{center}
\footnotesize
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}rrrrrr@{}}
\hline
$v$ & $10^{10}b_{v1}$ & $10^{10}b_{v2}$ & $10^{10}b_{v3}$ & $10^{10}b_{v4}$ & $10^{10}b_{v5}$\\
\hline
312 & 10335171015 & 11049274627 & 6649564776 & 7771401878 & 5565287055\\
315 & 10034472165 & 6458321537 & 3894992922 & 2613328615 & 1880949011\\
320 & 9358687756 & 11303902439 & 9144188493 & 6112792329 & 6187936112\\
324 & 9974325973 & 9428992443 & 5677395466 & 3801596978 & 2729712127\\
325 & 10535260811 & 10128326928 & 8305702660 & 5553801773 & 3981286981\\
330 & 10666901420 & 12303729905 & 9022073116 & 6031382077 & 9370839844\\
336 & 10337518418 & 7618262718 & 5152044890 & 7634031834 & 5467165597\\
\hline
\end{tabular*}
\end{center}
\clearpage
\noindent\textit{Coefficients of the smooth profiles (continued)}\hfill
$507\le v\le 735$

\begin{center}
\footnotesize
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}rrrrrr@{}}
\hline
$v$ & $10^{10}b_{v1}$ & $10^{10}b_{v2}$ & $10^{10}b_{v3}$ & $10^{10}b_{v4}$ & $10^{10}b_{v5}$\\
\hline
507 & 10156621511 & 11827032434 & 9622262687 & 6431508458 & 4608220328\\
510 & 10796327181 & 10064364224 & 12675023071 & 8466682048 & 6645715065\\
512 & 8983027383 & 14555642921 & 14784531796 & 24572058568 & 28106802804\\
520 & 10282045917 & 11256277842 & 8764095349 & 5859396899 & 4199569214\\
525 & 9828421105 & 9881499020 & 5948899412 & 3982599608 & 2858999720\\
528 & 10206388025 & 9158420281 & 5515052169 & 11317044675 & 8097889054\\
539 & 10297779253 & 11185996867 & 9734042342 & 6506028228 & 4661448735\\
\hline
\end{tabular*}
\end{center}
\clearpage
\noindent\textit{Coefficients of the smooth profiles (continued)}\hfill
$748\le v\le 1029$

\begin{center}
\footnotesize
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}rrrrrr@{}}
\hline
$v$ & $10^{10}b_{v1}$ & $10^{10}b_{v2}$ & $10^{10}b_{v3}$ & $10^{10}b_{v4}$ & $10^{10}b_{v5}$\\
\hline
748 & 10488794265 & 11294126539 & 7446552167 & 4981034778 & 3572167696\\
750 & 9859079621 & 10120618609 & 6092371165 & 4078247444 & 2927319519\\
756 & 9968575831 & 10082976141 & 6069785685 & 8746149458 & 6261535327\\
765 & 9978772915 & 11052949296 & 6651769577 & 4451179718 & 3193699799\\
768 & 9243519086 & 9002914595 & 12095326090 & 8080217393 & 19801410726\\
770 & 10552646227 & 10163297715 & 7233066888 & 4838711259 & 3470508041\\
780 & 10499970289 & 11298186150 & 8361228005 & 5590818670 & 4124747855\\
\hline
\end{tabular*}
\end{center}
\clearpage
\noindent\textit{Coefficients of the smooth profiles (continued)}\hfill
$1040\le v\le 1365$

\begin{center}
\footnotesize
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}rrrrrr@{}}
\hline
$v$ & $10^{10}b_{v1}$ & $10^{10}b_{v2}$ & $10^{10}b_{v3}$ & $10^{10}b_{v4}$ & $10^{10}b_{v5}$\\
\hline
1040 & 10218276823 & 10832017625 & 10295843326 & 6880562217 & 4928973079\\
1050 & 10081434847 & 10952882259 & 9098236376 & 6082157583 & 5644771900\\
1053 & 10613883019 & 9153067859 & 5511840715 & 3691227144 & 2650876531\\
1056 & 10403666817 & 9599098304 & 11447649690 & 7648433127 & 5477452279\\
1071 & 10153363821 & 10525464047 & 11129933331 & 7436622221 & 5326158727\\
1078 & 10261801106 & 9885425494 & 12809447740 & 11105199902 & 9856625659\\
1080 & 9611092749 & 10296486526 & 6197891915 & 4148594610 & 2977567182\\
\hline
\end{tabular*}
\end{center}
\clearpage
\noindent\textit{Coefficients of the smooth profiles (continued)}\hfill
$1372\le v\le 1755$

\begin{center}
\footnotesize
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}rrrrrr@{}}
\hline
$v$ & $10^{10}b_{v1}$ & $10^{10}b_{v2}$ & $10^{10}b_{v3}$ & $10^{10}b_{v4}$ & $10^{10}b_{v5}$\\
\hline
1372 & 9799272165 & 11234600692 & 6979093202 & 6048300127 & 4334500091\\
1375 & 9809145054 & 12106795654 & 7575260559 & 5066840373 & 3633457409\\
1377 & 10589109892 & 11280625947 & 6788375568 & 4542250379 & 3258750272\\
1386 & 10004307217 & 11335830139 & 7814144526 & 6567061090 & 5245420537\\
1400 & 10141163873 & 9776157334 & 7437823164 & 4975215444 & 3568011031\\
1404 & 10049973452 & 9860678009 & 10245828755 & 6944537016 & 4974669306\\
1408 & 10308878292 & 9820957164 & 5912574299 & 3958382866 & 2841702047\\
\hline
\end{tabular*}
\end{center}
\clearpage
\noindent\textit{Coefficients of the smooth profiles (continued)}\hfill
$1760\le v\le 2187$

\begin{center}
\footnotesize
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}rrrrrr@{}}
\hline
$v$ & $10^{10}b_{v1}$ & $10^{10}b_{v2}$ & $10^{10}b_{v3}$ & $10^{10}b_{v4}$ & $10^{10}b_{v5}$\\
\hline
1760 & 9868069774 & 9846838348 & 5928103009 & 3968735340 & 2849094988\\
1764 & 9804830494 & 10898810797 & 6559286478 & 4389524319 & 3149660257\\
1768 & 10352039855 & 11361061170 & 9305640379 & 6220426919 & 4575284714\\
1782 & 10194989260 & 8026000985 & 5710522891 & 6346784080 & 6228994336\\
1785 & 10092586613 & 10965816264 & 10232944167 & 6838629445 & 4899021032\\
1792 & 10139719490 & 9020091214 & 11879728541 & 7936485694 & 5683204360\\
1800 & 9299214946 & 10939595717 & 6583757430 & 4405838287 & 6310055306\\
\hline
\end{tabular*}
\end{center}
\clearpage
\noindent\textit{Coefficients of the smooth profiles (continued)}\hfill
$2197\le v\le 2688$

\begin{center}
\footnotesize
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}rrrrrr@{}}
\hline
$v$ & $10^{10}b_{v1}$ & $10^{10}b_{v2}$ & $10^{10}b_{v3}$ & $10^{10}b_{v4}$ & $10^{10}b_{v5}$\\
\hline
2197 & 10265407613 & 10646130463 & 10491330085 & 10921595064 & 10551797328\\
2200 & 10147610637 & 10893338894 & 10119511406 & 12041449583 & 11245451852\\
2205 & 10290979890 & 9617894151 & 9463045376 & 10330393461 & 7393138188\\
2210 & 10352014152 & 11062248623 & 11613109332 & 10408862718 & 9277064338\\
2240 & 10287710896 & 9858652752 & 9603288518 & 10406889400 & 7447778586\\
2244 & 10351888052 & 10802264818 & 10862439966 & 11342978131 & 10076395148\\
2250 & 9823393363 & 10400984640 & 9010078164 & 12075280264 & 11244555668\\
\hline
\end{tabular*}
\end{center}
\clearpage
\noindent\textit{Coefficients of the smooth profiles (continued)}\hfill
$2695\le v\le 3240$

\begin{center}
\footnotesize
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}rrrrrr@{}}
\hline
$v$ & $10^{10}b_{v1}$ & $10^{10}b_{v2}$ & $10^{10}b_{v3}$ & $10^{10}b_{v4}$ & $10^{10}b_{v5}$\\
\hline
2695 & 10118418180 & 10108667504 & 10187608909 & 9361748007 & 6701248576\\
2700 & 9502867639 & 8899988653 & 9118649375 & 8278990785 & 5927850511\\
2704 & 10202857596 & 10655321169 & 11025440850 & 8878397004 & 6933265101\\
2720 & 10369575102 & 10293811470 & 11676261448 & 10389854208 & 9265977587\\
2730 & 10200123462 & 10346806888 & 10907757080 & 10487947563 & 8076685924\\
2744 & 9851682694 & 10121232469 & 8670897082 & 9877150747 & 7069393391\\
2750 & 10076528255 & 10173393115 & 10197728480 & 9477150588 & 6783678992\\
\hline
\end{tabular*}
\end{center}
\clearpage
\noindent\textit{Coefficients of the smooth profiles (continued)}\hfill
$3250\le v\le 3861$

\begin{center}
\footnotesize
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}rrrrrr@{}}
\hline
$v$ & $10^{10}b_{v1}$ & $10^{10}b_{v2}$ & $10^{10}b_{v3}$ & $10^{10}b_{v4}$ & $10^{10}b_{v5}$\\
\hline
3250 & 10150308129 & 10240872213 & 10738848733 & 8586792164 & 7999653571\\
3264 & 10244832607 & 10516528535 & 11362013973 & 9903338059 & 9046319160\\
3267 & 10245727410 & 10432669803 & 9971453448 & 6664302477 & 4774501714\\
3276 & 10164553974 & 10138417895 & 11175990561 & 8873954834 & 6863877332\\
3300 & 10065940132 & 9859426331 & 10515168797 & 7026779198 & 5033413713\\
3315 & 10395989225 & 9994215621 & 11452282783 & 10805427878 & 7732448484\\
3328 & 10977665919 & 11278091562 & 10449747508 & 6983165005 & 6203559341\\
\hline
\end{tabular*}
\end{center}
\clearpage
\noindent\textit{Coefficients of the smooth profiles (continued)}\hfill
$3872\le v\le 65536$

\begin{center}
\footnotesize
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}rrrrrr@{}}
\hline
$v$ & $10^{10}b_{v1}$ & $10^{10}b_{v2}$ & $10^{10}b_{v3}$ & $10^{10}b_{v4}$ & $10^{10}b_{v5}$\\
\hline
3872 & 9962047375 & 10365817003 & 9735202892 & 7038345727 & 5041675520\\
3888 & 8730637410 & 7389585162 & 5420699517 & 9869795136 & 7064139682\\
3900 & 10100860357 & 9963791095 & 10901861287 & 9027258919 & 10386068769\\
3920 & 10125180218 & 9923549753 & 8824262570 & 7719517470 & 5528226764\\
3927 & 10316613619 & 9897460865 & 11030738347 & 11241910889 & 8044222064\\
3960 & 9955727666 & 9750179005 & 10176743138 & 7312775351 & 5237696308\\
3969 & 9923089420 & 9334303517 & 8759847711 & 6900193001 & 4942995001\\
3978 & 10174686231 & 10281333012 & 10595522001 & 10537654140 & 10447407053\\
3993 & 9953393748 & 9779307200 & 10072210634 & 7235755354 & 5182682407\\
4000 & 9737720561 & 7893057634 & 6757255965 & 7805516171 & 7077183718\\
\noalign{\vskip 2pt}
4004 & 10168913329 & 10786927446 & 10104312138 & 8482048671 & 7369812469\\
4032 & 11025855859 & 9258798815 & 8487858705 & 6416817332 & 4597726735\\
4046 & 10256920517 & 10883508216 & 10606866579 & 9722992002 & 9497806106\\
4050 & 9603568476 & 10145698736 & 6442949196 & 9129341724 & 6535244360\\
4056 & 10073661736 & 10364466611 & 10418370297 & 8684824655 & 7507173029\\
4080 & 10167723840 & 10592540558 & 10327620364 & 10271567139 & 10235808144\\
4095 & 10155553561 & 10832162100 & 9867764631 & 9037561151 & 6469686531\\
4096 & 10246583467 & 11806566423 & 12746746265 & 12961262863 & 14353474697\\
8192 & 10112220623 & 10321147472 & 12088766627 & 12015351468 & 13413674237\\
16384 & 9850499364 & 10299123585 & 9496718909 & 10732690845 & 12327335911\\
\noalign{\vskip 2pt}
32768 & 9681107755 & 9687062656 & 9785287801 & 8198318309 & 5870227364\\
65536 & 9517038611 & 8702114713 & 9078882115 & 7827429737 & 7264296350\\
\hline
\end{tabular*}
\end{center}
\clearpage
\section{Reproducing the certificate}\label[appendix]{reproduce}

The integer coefficients are printed in \cref{data}. The Python and C++
programs, coefficient files and verification logs are in the repository
\begin{center}
\url{https://github.com/marik-11/primitive_set_cutoff}
\end{center}
From the root of a fresh copy of the repository, run
\begin{verbatim}
python3 reproduce.py
\end{verbatim}
This command uses a temporary directory, builds the two flow
programs and compares the output of each with its reference log.
It requires Python 3.9 or later and GNU C++ with support for
\verb|__int128|. It does not use a numerical optimizer, third-party
Python modules or a network connection.

For a manual run, the equivalent commands are
\begin{verbatim}
python3 check_table.py
python3 check_bounds.py
g++ -std=c++17 -O3 flow.cpp -o flow
g++ -std=c++17 -O3 second.cpp -o second
python3 verify.py > run.txt
diff -u checks.txt run.txt
./second high.in low.in > audit.txt
diff -u independent.log audit.txt
\end{verbatim}
Here \texttt{check\_table.py} checks the labels and all 615 rows of
\texttt{appendix\_a.txt} against \texttt{profiles.txt}. The checks do not require a copy of the paper. To compare the printed
rows too, install Poppler's \texttt{pdftotext} and run
\begin{verbatim}
python3 check_table.py --pdf paper.pdf
\end{verbatim}
with the path to the PDF in place of \texttt{paper.pdf}. The program
\texttt{check\_bounds.py} checks scalar inequalities for the
error estimates, the prime sum and the division of the surplus.
The file \texttt{common.py} implements logarithm bounds and the
lower sum in \cref{sharp}. The main verifier creates or replaces
\texttt{high.in} and \texttt{low.in} and invokes the first flow
program on each. Both files begin with the number of networks.
Each network begins with the number of labels, followed by one
triple per label: the integer, its signed supply and its demand.

The two flow checks concern the same integer instances, with
different auxiliary networks. The proof of the passage to the
infinite divisibility order is in \cref{flowsection,high,low,deficit}.
The arithmetic of the enclosures and the network checks is in
\cref{arithmetic}.

\end{document}